\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,xcolor}
\definecolor{ink}{HTML}{154F65}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={How many exponentials does causal attention need? Exact circuits for varying temperature and for varying inputs},
 pdfauthor={Kunal Tyagi}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}
\definecolor{warm}{HTML}{F2DFB9}
\definecolor{cool}{HTML}{CBE6EA}
\definecolor{pale}{HTML}{EEF1F4}
\newcommand{\lagcell}[2]{\colorbox{#1}{\makebox[25pt][c]{\strut$#2$}}}
\newcommand{\RR}{\mathbb R}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\soft}{\widetilde O}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\allowdisplaybreaks[1]
\title{\bfseries How many exponentials does causal attention need?\\[7pt]
\large\mdseries Exact circuits for varying temperature and for varying inputs}
\author{Kunal Tyagi\\[2pt]
\small\href{mailto:hello.jay.tyagi@gmail.com}{\texttt{hello.jay.tyagi@gmail.com}}}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Fix the queries, keys and values of a causal attention head. How many scalar exponentials does one sum of its outputs require as the inverse temperature varies over an open interval? We first answer a general question about finite families of quotients of exponential sums with real coefficients and polynomial exponents. After cancellation, the minimum equals the rational rank of the union of the within-output support differences. This count survives prescribed orders of differentiation, even with free arithmetic, local algebraic gates and logarithms.

For causal attention, count the distinct triples of query type, key type and positive lag on rows with nonconstant visible values. Under rational independence of the scores shifted by the row's self score, this count $T$ is necessary and sufficient even for the unweighted sum with binary values. For fixed-width rotary heads we compute all rows in $\soft(n+T)$ exact operations, including discovery of the occupied lags. At unit inverse temperature, even the scalar head with $Q=K=V=x$ needs $n(n-1)/2$ exponential calls for one sum on any open set of real inputs. A separate appendix examines repetition and rounding in one trained model.
\end{abstract}

\section{A quadratic lower bound for one scalar sum}\label{section1}
For $n\ge1$ index a sequence by $0\le i<n$. A joint type $a_i$ fixes both a query and a key. A real value $v_i$ may vary between occurrences of the same type. At lag $\ell=i-j$ let the score be $s_{ij}=s_{a_i a_j}(\ell)$. For inverse temperature $t$ define
\[
 y_i(t)=\frac{\sum_{j\le i} v_j\exp(t s_{ij})}
                    {\sum_{j\le i}\exp(t s_{ij})},\qquad
 F(t)=\sum_{i=0}^{n-1} c_i y_i(t),\quad c_i\ne0.
\]
All data except $t$ are fixed. Let $I$ be the suffix starting at the first $i$ with $v_i\ne v_0$, empty if none exists. These \emph{active} rows are precisely those whose visible values are nonconstant. Define
\[
 G=\{(a_i,a_j,i-j):i\in I,\ j<i\},\qquad
 T=|G|,\qquad \lambda_{ab\ell}=s_{ab}(\ell)-s_{aa}(0).
\]
\begin{theorem}\label{main}
Suppose $(\lambda_\gamma)_{\gamma\in G}$ are linearly independent over $\QQ$. On any nonempty open interval, the minimum number of scalar exponential calls to compute $F$, all $y_i$ together, or any fixed derivative $F^{(k)}$ separately is exactly $T$ in the following model.
\end{theorem}

\paragraph{Cost model.}
A program has one real input $t$, arbitrary fixed real constants and a bounded number of steps. It may branch on signs, use field operations, take real logarithms and exponentials, and select simple real roots of nonzero polynomials over earlier values. Root gates follow locally consistent branches. Each operation must be defined on the path that uses it. A variable power is implemented through its constituent operations.

The cost is the worst-case number of scalar exponential calls. Programs and constants may depend on the fixed data. Finding exact relations and raising values to arbitrarily large integer powers carry no exponential charge. A single fixed input would allow every output to be stored as a constant. On an interval, even one scalar function can require many calls.

\paragraph{The effect of repetition.}
Take $v_0=0$ and all later $v_i=1$. With distinct types $T=n(n-1)/2$. With one type $T=n-1$. A word that repeats a block of $p$ distinct types satisfies $T=\sum_{\ell=1}^{n-1}\min(p,n-\ell)$, since each lag determines the key type from the query type. All three counts allow the same one-dimensional input and output.

\begin{figure}[ht]
\centering
\begin{minipage}[c]{0.50\linewidth}
\centering\small
\setlength{\tabcolsep}{1.4pt}
\begin{tabular}{c@{\quad}ccccc}
 & $A_0$ & $B_1$ & $A_2$ & $B_3$ & $A_4$ \\[2pt]
$A_0$ & $1$ \\[1pt]
$B_1$ & \lagcell{cool}{u} & $1$ \\[1pt]
$A_2$ & \lagcell{warm}{w} & \lagcell{cool}{v} & $1$ \\[1pt]
$B_3$ & \lagcell{pale}{x} & \lagcell{pale}{y} & \lagcell{cool}{u} & $1$ \\[1pt]
$A_4$ & \lagcell{pale}{z} & \lagcell{pale}{s} & \lagcell{warm}{w} & \lagcell{cool}{v} & $1$
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{0.45\linewidth}
\small
\textbf{Ten past edges, seven weights.}
The two $u$ entries both use $(B,A,1)$.
The two $v$ entries reverse the types.
The two $w$ entries use $(A,A,2)$.
The four gray cells each introduce one more triple.
\end{minipage}
\caption{Shifted causal weights for the word $ABABA$ and values $(0,1,1,1,1)$. Rows query the columns. The diagonal costs no exponential. Under the independence assumption, even the sum of the five outputs requires seven calls.}
\label{fig:lags}
\end{figure}

\paragraph{From a gate count to an algorithm.}
Figure~\ref{fig:lags} shows which edges share a weight. Theorem~\ref{rank} gives the exact count after algebraic cancellation. Corollary~\ref{cor:input} treats shared token inputs at fixed temperature. Section~\ref{section5} shows why arbitrary nonzero row weights preserve the count. For rotary scores, Theorem~\ref{evaluation} gives an algorithm with at most $T$ exponential calls, even without independence. At fixed widths its total work matches the lower bound up to logarithmic factors when independence holds and at least one row is active. Already-rounded binary scores form an important exception to the quadratic conclusion. A single exponential and possibly enormous integer powers suffice in that case.

\paragraph{Relation to prior results.}
Mausberg~\cite{mausberg} recovers exponentials of differences through the Jacobian with respect to freely variable values and discusses higher derivatives of a raw sum. Counting field generators already suggests the corresponding gate bound for free values. Konda~\cite{konda} formalizes the Laurent ring for decoder identities. Classical differential systems~\cite{srinivasan,singer} explain the scaling symmetry of a reduced fraction and the role of primitive extensions. Theorem~\ref{rank} gives a direct real-variable proof and an explicit gate count in this setting. We make no priority claim for the underlying differential algebra.

Fischer~\cite{fischer-sparse,fischer-sumsets} supplies the sparse convolution and transposition machinery. Alman and Song~\cite{alman} use Toeplitz structure in approximate rotary attention. Transformer-VQ~\cite{lingle} aggregates repeated keys and Conv-Basis~\cite{liang} uses convolutional decompositions. Usami and colleagues~\cite{usami} count atoms in a fused head. A program may generate many atoms using products of very few exponentials. The atom and program costs answer different questions.

\section{The exact count after cancellation}\label{section2}
Consider a finite list of outputs
\[
 f_\nu(t)=\frac{\sum_j b_{\nu j}\exp(p_{\nu j}(t))}
                    {\sum_j d_{\nu j}\exp(r_{\nu j}(t))}
\]
with real coefficients and real polynomial exponents. Require nonvanishing denominators on a nonempty open interval. Absorb the constant part of each exponent into the corresponding coefficient. The additive group $\Gamma$ generated by the remaining exponents is finitely generated and torsion free, hence has an integral basis. Write $X_p=\exp(p(t))$, with $X_pX_q=X_{p+q}$.

\paragraph{The rank after cancellation.}
In the Laurent polynomial ring on the basis exponentials over $\RR$, reduce each output to a coprime pair $P_\nu/Q_\nu$. Choose $0/1$ for zero. Let $S_\nu$ be the union of the two supports, viewed as elements of $\Gamma$. Define
\[
 r=\dim_{\QQ}\spn_{\QQ}\bigcup_\nu\{p-q:p,q\in S_\nu\}.
\]
A common monomial shift of one pair has no effect. Differences are taken only within an output. No comparison of arbitrary shifts between outputs enters the formula.
\begin{theorem}\label{rank}
The minimum scalar exponential count is $r$. The same count holds if each requested function is replaced by a derivative of any prescribed finite order, possibly different for each function.
\end{theorem}
\begin{proof}[Proof of the upper bound in Theorem~\ref{rank}]
Take an integral basis of the subgroup generated by these differences. Its size is $r$. For each pair choose $p_0\in S_\nu$ and multiply both entries by $X_{-p_0}$. Every remaining exponent then belongs to this subgroup. Integer powers of the $r$ basis exponentials suffice. The reduced denominator divides the original up to a unit, so no pole is introduced. Differentiation uses the same exponentials since $X_p'=p'X_p$.
\end{proof}

\paragraph{Why reduction matters.}
Take slopes $0,a,b,a+b$ and values $0,1,0,1$. The output is
\[
 \frac{e^{at}(1+e^{bt})}{(1+e^{at})(1+e^{bt})}
   =\frac{e^{at}}{1+e^{at}} .
\]
When $a\ne0$ the reduced rank is one, even if $a,b$ are rationally independent. The lower bound below proceeds in two steps. A field containing the output must contain the exponentials of the surviving differences. We then show that logarithms cannot supply any of their missing transcendence degree.

\subsection{Recovering the exponentials}\label{section3}
A program can hide a quotient inside many intermediate expressions. We therefore ask which functions must be present in the field generated by all intermediate values. Closure under differentiation is the key constraint on that field.

A bounded computation has an analytic execution on some open subinterval. Induct along a path, shrinking the interval at comparisons whose analytic test is not identically zero. Regular algebraic choices admit local analytic branches. Work in a common field of real meromorphic germs there with derivation $(\,\cdot\,)'$. Its constants are the reals. The field generated over $\RR(t)$ by any executed prefix is closed under differentiation, by the chain rule and implicit differentiation. Indeed a simple root $y$ of $P(Y)$ satisfies $y'=-(\partial_t P)(y)/(\partial_Y P)(y)$, where $\partial_t$ differentiates the coefficients.

Distinct normalized polynomials $p$ give functions $X_p$ linearly independent over $\RR(t)$. Clear rational denominators and extend an alleged identity to the real line. Order its polynomials by eventual size at $+\infty$. After division by the largest exponential, every other term tends to zero, whereas its nonzero polynomial coefficient cannot. Thus the Laurent ring embeds faithfully and rationally independent exponents give algebraically independent exponentials~\cite{mausberg,konda}.

\begin{lemma}[Separation by logarithmic derivatives]\label{lem:separate}
Let $K$ be a differential subfield of the germ field containing $\RR(t)$. Suppose nonzero germs $x_i$ satisfy $x_i'/x_i\in K$ and $x_i/x_j\notin K$ for distinct indices $i,j$. Then the $x_i$ are linearly independent over $K$.
\end{lemma}
\begin{proof}
Otherwise, take a shortest relation $\sum b_i x_i=0$ with $b_1=1$. Differentiate and subtract $x_1'/x_1$ times the relation. The first term disappears. Minimality forces every coefficient to vanish. Hence $(b_i x_i/x_1)'=0$ for each remaining term, contradicting the distinct classes.
\end{proof}

\begin{lemma}[Recovery from a reduced quotient]\label{lem:recover}
If $0\ne f=P/Q$ in reduced form belongs to $K$ as above, then $X_{p-q}\in K$ for every $p,q$ in the union of the two supports.
\end{lemma}
\begin{proof}
Partition the union of supports by $p\sim q$ when $X_p/X_q\in K$. Write $P_C,Q_C$ for the terms from class $C$. Divide the terms of each class by a representative monomial. Their resulting coefficients lie in $K$, so Lemma~\ref{lem:separate} applied to $P-fQ=0$ gives $P_C-fQ_C=0$ for each class. Consequently $P_CQ=PQ_C$ as Laurent polynomials. Neither restricted sum can be zero for a nonempty class. Unique factorization gives $P_C=HP$ and $Q_C=HQ$ for a common Laurent polynomial $H$.

Under eventual order the extreme exponents of a product add, since the two extreme products are unique. Support containment forces $\min H\ge0$ and $\max H\le0$, referring to exponents. Thus $H$ is constant and only one class exists. All within-output ratios $X_{p-q}$ lie in $K$, even when $P$ and $Q$ share some monomials.
\end{proof}

\subsection{Counting calls along a program path}\label{section4}
\begin{proof}[Proof of the lower bound in Theorem~\ref{rank}]
Choose $r$ rationally independent differences in the definition of the rank. Let $U$ be the list of their exponentials. For each prefix of the analytic execution let $K$ be its field and track the quantity
\[
 \delta(K)=\trdeg_{K}K(U).
\]
It starts at $r$ by the algebraic independence proved above. It is zero once the field contains all the original functions by Lemma~\ref{lem:recover}. Adjoining one element decreases it by at most one, by the tower rule. Algebraic gates leave it unchanged.

\paragraph{Why free logarithms do not lower this count.}
We show that adjoining any primitive $z$ with $z'\in K$ leaves $\delta$ unchanged. This is a special case of the principle behind the Kolchin--Ostrowski theorem~\cite{srinivasan}. Suppose $z$ is transcendental over $K$. First take a nonzero $v=A(z)/B(z)\in K(z)$ with $v'/v=u\in K$. If $a,b$ are the leading coefficients of the two polynomials, compare highest possible degrees in
\[
 A'B-AB'=uAB.
\]
Differentiating powers of $z$ strictly lowers their degree. Hence $a'b-ab'=uab$, giving $(vb/a)'=0$ and $v\in K$.

Now let a maximal independent sublist of $U$ over $K$ become dependent over $K(z)$. A polynomial relation is a linear relation among distinct monomials with logarithmic derivatives in $K$. The separation argument in Section~\ref{section3} over $K(z)$ puts the ratio of some two monomials in $K(z)$. By the preceding paragraph it lies in $K$, contradicting independence. A real logarithm of an earlier positive gate has derivative in the earlier field, as required.

\paragraph{Only derivatives requested.}
If the output is $f^{(k)}$, adjoin $f^{(k-1)},\ldots,f$ in this order to the final field. Every adjunction is a primitive, so none lowers $\delta$. Repeat for all outputs. The enlarged field must have $\delta=0$, so at least $r$ exponential calls occurred on the original path.
\end{proof}

\section{Why one weighted sum suffices}\label{section5}
\begin{proof}[Proof of Theorem~\ref{main}]
For each $\gamma\in G$ put $X_\gamma=\exp(t\lambda_\gamma)$. For $i\in I$ write $X_{ij}$ for the variable of edge $(i,j)$ when $i>j$ and put $X_{ii}=1$. By independence these are freely generated Laurent variables, one per positive triple. In the coordinates shifted by the self score,
\[
 Z_i=1+\sum_{j<i}X_{ij},\qquad N_i=v_i+\sum_{j<i} v_jX_{ij},\qquad y_i=N_i/Z_i.
\]
Within a row all positive lags differ, so its variables are distinct. For $i\in I$, the affine form $Z_i$ is prime and $N_i$ is not proportional to it. This remains true after inverting the variables because $Z_i$ divides no monomial. Different rows have different numbers of terms and therefore cannot be Laurent associates.

\paragraph{A denominator for the full sum.}
Fold all constant rows into a constant $C$. The common denominator $B$ and numerator $A$ of $F$ are
\[
 B=\prod_{i\in I} Z_i,\qquad
 A=CB+\sum_{i\in I} c_i N_i\!\!\prod_{k\in I\setminus\{i\}}\!\!Z_k .
\]
Modulo $Z_i$ only the $i$th term survives. It is nonzero in the quotient domain since $c_i\ne0$ and none of its factors vanish there. Thus $B$ is already reduced. Its coefficients are positive on its support, which contains the constant monomial and each individual $X_\gamma$. Choose that variable in one factor and the constant in every other factor.

The rank in Theorem~\ref{rank} is therefore $T$. Evaluating the shifted variables and using arithmetic attains it. Any program returning all $y_i$ also gives $F$ with no further exponential calls. The derivative statement follows directly from Theorem~\ref{rank}. The argument includes $T=0$.
\end{proof}

\paragraph{Vector values.}
With several channels, define $I$ by vector inequality. All active rows are visible to one fixed linear functional chosen outside the finitely many proper hyperplanes orthogonal to $v_j-v_0$ for $v_j\ne v_0$. Apply the scalar proof to the projected values for a lower bound on returning every row. The same table serves all channels.

\subsection{Fixed temperature and variable token inputs}
A single variable can also probe an ordinary attention map with fixed parameters. The key is to scale every input by the same factor. Scores then vary quadratically and values vary linearly. Dividing out the linear factor returns us to Theorem~\ref{rank}.

\begin{corollary}[A scalar readout on an open input set]\label{cor:input}
Let $z=(z_0,\ldots,z_{n-1})$ range over any nonempty open subset of $(\RR^d)^n$. At fixed temperature, absorbed into the coefficients, let
\[
 s_{ij}=z_i^\top B_{ij} z_j+\beta_{ij},\qquad v_j=u^\top z_j,\qquad
 y_i=\frac{\sum_{j\le i}v_j e^{s_{ij}}}{\sum_{j\le i} e^{s_{ij}}}.
\]
All matrices, biases and the nonzero vector $u$ are fixed. If every $B_{ij}$ with $j<i$ is nonzero, the minimum worst-case exponential count for $\sum_i c_i y_i$, with every $c_i\ne0$, is $n(n-1)/2$. The gate model is that of Theorem~\ref{main}, with the token coordinates as inputs. This includes $s_{ij}=x_i x_j$ and $v_j=x_j$ for scalar tokens.
\end{corollary}
\begin{proof}
Define $P_{ij}(z)=z_i^\top B_{ij}z_j-z_i^\top B_{ii}z_i$ for $j<i$. Any nonzero rational linear combination of the $P_{ij}$ is a nonzero polynomial. In fact a pair with nonzero coefficient supplies a mixed monomial in tokens $i$ and $j$ that cannot appear in a self term or any other causal pair. Choose $z^*$ in the open set avoiding the countably many resulting polynomial zero sets and the finitely many hyperplanes where two values agree. These excluded sets have measure zero.

Restrict a program to $z=t z^*$ near $t=1$ and divide its answer by $t$. Only field operations and constants are needed for this reduction. The resulting sum has fixed values $u^\top z_j^*$ and shifted weights
\[
 e^{\beta_{ij}-\beta_{ii}} X_{ij},\qquad
 X_{ij}=\exp\!\big(t^2 P_{ij}(z^*)\big) \quad (j<i).
\]
The exponents are rationally independent. Each row after the first has a prime affine denominator with constant term one and positive coefficients, and a numerator that is not proportional to it. The reduction modulo each denominator above applies unchanged. Theorem~\ref{rank} therefore charges one call per past edge. Conversely, directly evaluating $e^{s_{ij}-s_{ii}}$ on each past edge achieves the count for all inputs.
\end{proof}

\paragraph{Several heads.}
For $H$ heads indexed by $a$, assume the matrices $\{B^{(a)}_{ij}:1\le a\le H\}$ are linearly independent over $\QQ$ for each fixed $j<i$. Allow a separate nonzero $u^{(a)}$ and nonzero coefficients $c_i^{(a)}$. The same proof gives $Hn(n-1)/2$ calls for the single sum over heads and rows. A rational relation would have a nonzero mixed coefficient matrix at some pair. Avoid the equal-value hyperplanes in every head. Different nontrivial rows across heads then involve disjoint variables, so their denominators cannot be associates. Identical heads can violate the hypothesis and share their tables.

\subsection{Which rotary instances have full rank?}\label{section7}
In a rotary head take $s_{ab}(\ell)=q_a^\top R_\ell k_b$. The matrices are block rotations by multiples of fixed angular frequencies with $R_0=\mathrm{Id}$. A conventional score scale can be included in $t$. Either relative sign convention works.

\paragraph{One fixed frequency suffices.}
Fix the word and suppose one block has a nonzero real algebraic angular frequency $\theta$, in radians. For almost every choice of the real query and key coordinates, the required independence holds. Indeed, $z=\exp(\mathrm{i}\theta)$ is transcendental by the Hermite--Lindemann theorem~\cite{lindemann}. A nontrivial rational combination of $1$ and $\cos(\ell\theta)$ at distinct positive lags cannot vanish. Substitution of $(z^\ell+z^{-\ell})/2$ would give a nonzero Laurent polynomial over $\QQ$ vanishing at $z$.

For each proposed nonzero integer relation on the shifted scores, choose an ordered type pair $(a,b)$ with a nonzero coefficient. In the chosen block the coefficient of $q_{a,1}k_{b,1}$ is a nontrivial combination of these cosines and possibly a constant from the self shifts. Thus the relation defines a nonzero polynomial in the coordinates. Its zero set has measure zero. Take a countable union over integer vectors. The same proof works for every frequency with transcendental $z$, hence also for almost every frequency if it varies.

\paragraph{An explicit instance with identical keys.}
Use one block at frequency one, $k_j=(1,0)$, $q_i=(\alpha^i,0)$ with $\alpha=2^{1/n}$, and binary values $(0,1,\ldots,1)$. All $n(n-1)/2$ shifted slopes $\alpha^i(\cos(i-j)-1)$ are independent over $\QQ$. Indeed, group any proposed relation by lag. Transcendence of $\exp(\mathrm{i})$ over the algebraic numbers forces every cosine coefficient to vanish. For lag $\ell$ this gives $\sum_{i=\ell}^{n-1} b_{i,\ell}\alpha^i=0$ with rational coefficients. Eisenstein's criterion at two makes $X^n-2$ irreducible, so all $b_{i,\ell}$ vanish. Here the temperature varies and the algebraic degree of the coordinates grows with $n$.

\paragraph{Fixed rational vectors.}
If all $q_a,k_b$ are rational and rotations are exact, shifted scores lie in the rational span of 1 and each block's sine and cosine at each positive lag. Thus $r\le1+d(n-1)$, even for irrational rotations, by expanding the bilinear forms. A common scale does not affect this bound.

\paragraph{Scores rounded in binary.}
A finite table of real binary floating-point scores consists of integer multiples of a common positive real number. The shifted scores have the same property. With those scores treated as exact constants, the rational rank is at most one. The implied arithmetic can be impractical. The operation counts in Appendix~\ref{cpu} describe specific implementations.

\paragraph{Distinct slopes can still be dependent.}
Take distinct types with shifted slopes $\lambda_{10}=1$, $\lambda_{20}=2$ and $\lambda_{21}=\sqrt 2$. Set $v=(0,1,0)$ and $c_i=1$. With $x=e^t$ and $z=e^{\sqrt2t}$ the sum is
\[
 F=\frac{1}{1+x}+\frac{z}{1+x^2+z}.
\]
The two denominator factors are nonassociate primes and both survive. The product contains $1,x,z$, so exactly two calls suffice and are necessary, despite three distinct shifted slopes. These scores are realized by already rotated queries $0,e_1,e_2$ and keys $(4,10),(3,8+\sqrt2),(0,8)$.

\section{Sparse evaluation under a causal mask}\label{section8}
Here we also count arithmetic. Each exact real field operation, scalar exponential, comparison and word operation on a bounded integer index costs one unit. Write $\soft$ to suppress logarithmic factors in $n$.

\begin{theorem}\label{evaluation}
Let the whole sequence be available, with $d$-dimensional queries and keys, $d_v$-dimensional values and rotary scores $s_{ab}(\ell)=q_a^\top R_\ell k_b$. Supply the one-step rotation constants. Define $I$ by vector inequality and form $T$ as in Section~\ref{section1}. A deterministic algorithm evaluates all rows in
\[
          \soft\big((n+T)(d+d_v)\big)
\]
operations with at most $T$ scalar exponential calls. The cost includes identifying the types and discovering their occupied lags. No independence assumption is needed.
\end{theorem}

\subsection{Finding the differences}
Find the joint types by exact lexicographic sorting in $O(nd\log(2n))$ operations. Scan the values and copy skipped outputs in $O(nd_v)$ operations. If $I$ is empty this completes the algorithm. Otherwise precompute rotations through lag $n-1$ in $O(nd)$ arithmetic from the one-step blocks.

Let $A_a=\{i\in I:a_i=a\}$ and $B_b=\{j:a_j=b\}$. Index only nonempty sets. Write $S_{ab}=A_a-B_b$ for the set of signed differences. Let $h$ count active query types and $D=T+h$ count occupied nonnegative triples.

\paragraph{The causal accounting.}
Each negative triple reverses to a distinct positive triple. Indeed $i\in I,\ j>i$ implies $j\in I$ by the suffix property. Some positive triples with keys before the suffix have no reverse. Hence
\[
 \sum_{a,b}|S_{ab}|\le 2T+h,\qquad
 \sum_{a,b}(|A_a|+|B_b|)\le2\sum_{a,b}|S_{ab}|.
\]
The second inequality uses a translate of each input set inside the difference set, up to reflection. It pays for iterating even over type pairs having no causal edge. The last row alone gives $T\ge n-1\ge h$.

\paragraph{Deterministic support discovery.}
For a pair $A,B$ put $s=|A-B|$. At level $u$ replace each index by its floor after division by $2^u$, dropping duplicates. Each original difference gives only a floor or ceiling at that scale, so the coarse difference set $S_u$ has size at most $2s$. Start at $u=\lceil\log_2 n\rceil$ with $\{0\}$. Refine using
\[
 S_{u-1}\subseteq \{2s'+e:s'\in S_u,\ e\in\{-1,0,1\}\}.
\]
On this superset, convolve the finer indicator vectors with the second set reflected. Retain exactly positive counts. Fischer's known-superset circuit~\cite[Lemma~4.4]{fischer-sparse} over $\RR$ (choose $\omega=2$ of infinite multiplicative order) on at most $6s$ candidates costs $O(s\log^2(2n))$ per level including construction. Drop candidates outside $[1-n,n-1]$. Encode $i,j$ at $i+1,n-j$ and read index $n+1+\ell$. Sorting and deduplication fit in this bound. Thus discovery costs $O(D\log^3(2n))$ for all pairs, with no exponential calls.

\subsection{Applying the operator by transposition}\label{section9}
For one type pair abbreviate $A=A_a$, $B=B_b$ and $S=A-B$. With independent formal inputs $x_i,z_j$ compute
\[
 p_\ell=\sum_{i\in A,\ j\in B:\ i-j=\ell} x_i z_j,\qquad
 H=\sum_{\ell\in S}w_\ell p_\ell .
\]
The real circuit in~\cite{fischer-sparse,fischer-sumsets} uses $\soft(|S|)$ operations. One description computes moments $\sum_i i^k x_i$ and $\sum_j(-j)^k z_j$ through order $|S|-1$. Convolve the two moment lists divided by $k!$ and multiply the result at $k$ by $k!$. The binomial theorem gives $\sum_{\ell\in S}\ell^k p_\ell$. Invert the Vandermonde map at the known distinct nodes. Fast evaluation, interpolation and transposition give the stated cost~\cite{fischer-sumsets}. The linear maps use only node and integer constants as divisors. Signed and zero data are legitimate. No coefficient is deleted because of a numerical value.

\paragraph{Use the derivative of a scalar circuit.}
Set $w_\ell=0$ on negative lags, $w_0=1$ when present and $w_\ell=e^{t\lambda_{ab\ell}}$ on positive lags. Hold these weights fixed. Reverse differentiation of $H$ gives in the same asymptotic time~\cite{fischer-sparse,fischer-sumsets,saha}
\[
 \partial_{x_i} H=\sum_{j\in B:j\le i}w_{i-j}z_j,\qquad
 \partial_{z_j} H=\sum_{i\in A:i\ge j}w_{i-j}x_i.
\]
Use the first formula on ones and each value channel. Add the contributions across key types and divide by the denominator. The score table requires $O(dD)$ arithmetic and exactly $T$ exponentials. The products require $\soft((1+d_v)D)$ arithmetic. Including construction, this proves Theorem~\ref{evaluation} since $D\le 2T$.\hfill$\square$

\paragraph{Derivatives.}
For order $m>0$, replace each positive-lag weight by $\lambda_{ab\ell}^m w_\ell$ and self weights by zero. From $N=Zy$ recover successive derivatives by the product rule. At fixed order the asymptotic bound is unchanged. For the first derivative of the shifted log normalizer use $Z'/Z$.

\paragraph{Limits of the arithmetic model.}
When $I$ is nonempty, $T\ge n-1$. Thus under independence Theorem~\ref{main} matches total time up to logarithms at fixed widths. Moment inversion may be ill-conditioned and intermediates arbitrarily large. Exact zero decisions and even exponentiation after the self shift can cause difficulties in finite precision. The bound gives no bit complexity or numerical stability guarantee. Approximation, arbitrary online appends and lower bounds for memory transfers~\cite{mausberg,li} remain separate questions.

\section{Derivatives, losses and batches}\label{section6}
\subsection{Changing one value can restore a quadratic cost}
Let $G_*$ be the set of positive triples on rows $i\ge1$, with $T_*=|G_*|$. In Propositions~\ref{prop:partial} and~\ref{prop:entropy} assume rational independence of the shifted slopes on $G_*$. Extend the table to $G_*$ with $Z_0=X_{00}=1$. Write $p_{ij}=X_{ij}/Z_i$ for probabilities in these shifted coordinates.

\begin{proposition}\label{prop:partial}
For scalar values and fixed scores, $\partial F/\partial v_0$ and each of its inverse-temperature derivatives cost exactly $T_*$ exponentials.
\end{proposition}
\begin{proof}
$\partial F/\partial v_0=\sum_i c_i p_{i0}$. In every nontrivial row only one numerator term survives, so this is Theorem~\ref{main} with values $(1,0,\ldots,0)$. Even equal values can vary independently.
\end{proof}

\paragraph{Gap.}
With distinct types and values $(0,\ldots,0,1)$, we have $T=n-1$ and $T_*=n(n-1)/2$. For all-zero values the forward output is constant but the partial derivative still costs $T_*$. Varying all values together gives derivative $\sum_i c_i$.

\begin{proposition}\label{prop:entropy}
Fix any target distribution $\pi_{ij}$ on each row's visible keys. The weighted cross-entropy $L=-\sum_i c_i\sum_{j\le i}\pi_{ij}\log p_{ij}$ and every fixed inverse-temperature derivative each cost exactly $T_*$ exponentials.
\end{proposition}
\begin{proof}
Set $\lambda_{ii}=0$, $\lambda_{ij}=s_{ij}-s_{ii}$ and $\mu_i=\sum_{j\le i}\pi_{ij}\lambda_{ij}$. Then
\[
 L=\sum_i c_i(\log Z_i-t\mu_i),\qquad
 L'=\sum_i c_i\left(\frac{\sum_{j<i}\lambda_{ij} X_{ij}}{Z_i}-\mu_i\right).
\]
For $i\ge1$ the numerator $\sum_{j<i}\lambda_{ij} X_{ij}$ before subtraction of $\mu_i$ is nonzero and lacks a constant term. Section~\ref{section5} applies directly to $L'$ with these row-specific coefficients. Theorem~\ref{rank} covers higher derivatives. The field of a program for $L$ already contains $L'$ by closure under differentiation. The displayed formula gives the upper bound. Dense targets supplied at runtime may cost quadratic time to read. Here the targets are fixed.
\end{proof}

\subsection{Independent gradients at repeated states}\label{section10}
Differentiating through tied queries sums their adjoints. For independent perturbations use the partition only at the evaluation point. With upstream vectors $g_i$ put $f_i=g_i/Z_i$, $b_i=f_i^\top y_i$ and $H_{ij}=X_{ij}(f_i^\top v_j-b_i)$. Direct differentiation gives, with $\ell=i-j$,
\[
 \bar v_j=\sum_{i\ge j}X_{ij} f_i,\qquad
 \bar q_i=t\sum_{j\le i} H_{ij} R_\ell k_{a_j},\qquad
 \bar k_j=t\sum_{i\ge j} H_{ij} R_\ell^\top q_{a_i}.
\]
Row sums of $H$ vanish, removing any derivative of the score shift. Set all negative-lag kernels to zero. For visible lags use coordinate kernels $w_\ell(R_\ell k_b)_p$ and $w_\ell(R_\ell^\top q_a)_p$. Apply the first to values and ones, then contract with $f_i$ and subtract the ones product times $b_i$. Apply the transpose of the second to $f_i$ and $b_i$, contract with $v_j$ and subtract the $b_i$ product. For $\bar v$ apply the transpose with weights $w_\ell$ to $f_i$.

For query and key adjoints, rows before $I$ contribute zero. To obtain independent value adjoints, use all rows after row zero, then add $g_0$ directly to $\bar v_0$. The cost is $\soft((n+T_*)(d+1)(d_v+1))$ with at most $T_*$ exponentials. For tied gradients, reverse the full circuit with the partition fixed. This gives additive width dependence as in Theorem~\ref{evaluation} with $T_*$ replacing $T$. Retain any skipped row whose equal values can split under the allowed perturbations.

\subsection{Several sequences at one temperature}
Assume a common type system and score rule, with independent shifted slopes over $\QQ$ on the union of the active triples. For all individual row outputs, the minimum is the size of that union. Form it using \emph{each sequence's own active suffix}. Each variable occurs in a reduced active row with unit denominator constant.

For a scalar batch sum, first group equal shifted denominators and add the weighted numerators. Drop any group whose numerator is proportional to its denominator, including nonzero multiples. The remaining denominators are ordinary polynomials with constant term one, so their minimum exponent in every variable is zero. A translating monomial between two supports is therefore trivial and the unit coefficient must be one. The proof in Section~\ref{section5} now gives exactly the number of distinct positive triples in the surviving denominators. Two identical score rows with complementary binary values already show why this step matters.

Arithmetic remains per sequence. Theorem~\ref{evaluation} gives no time bound in terms of the union alone.

\section{Finite checks and reproducibility}\label{section11}
\paragraph{Symbolic checks.}
For $87{,}380$ pairs of binary type and value words through length eight, \texttt{check\_rank.py} uses one formal exponential per triple. Reduced support rank and the predicted count agree with an infinitesimal rescaling test. It replaces $X_j$ by $X_j\exp(u_jz)$, clears the squared denominator in the derivative at $z=0$ and collects like monomials before taking coefficient rank in $u$. The full independent value Jacobian costs more exponentials in $18{,}984$ pairs. There are 510 type words and 13 additional cases of cancellation or rational relations.

The script \texttt{check\_scalar.py} divides out the polynomial greatest common divisor of the full sum and checks the first-value derivative. All 680 cases through length four with two weight choices pass, as do 512 sums and differences of ordered pairs of length-two words. Of 256 positive sums, eight combine nonconstant terms to a constant. Of 256 differences, 64 have zero derivative when both first values move together.

\paragraph{Convolution and adjoints.}
All 225 ordered pairs of nonempty subsets of four sites pass the exact support and rational action tests in \texttt{check\_action.py}. Thirteen numerical cases give peak absolute discrepancies of $5.0\times 10^{-16}$ for outputs, $2.0\times 10^{-15}$ for adjoints and $7.8\times 10^{-15}$ for complex-step checks. The prototype uses dense rational moment products with binary64 rounding and floating-point operations elsewhere. These finite checks establish neither numerical stability nor independence for trained scores.

\paragraph{Reproduction.}
Run \texttt{bash reproduce.sh -{}-checks-only} in a fresh extraction of the reproduction archive to repeat these checks and audit the recorded results. In \texttt{results/rank.json} the count $T$ is $D-h$. The corresponding count in \texttt{results/action.json} is $D-r$, where that file uses $r$ for the number of active query types. Both subtract the distinct self triples. The README describes the separate CPU procedure. The archive includes code, protocols and measurements. It excludes model weights and corpus text.

\clearpage
\appendix
\setlength{\intextsep}{9pt}
\setlength{\abovecaptionskip}{6pt}
\section{An audit of local state reuse in a hybrid model}\label{cpu}
At 192 tokens, pooling local types and lags beyond shared prefixes saved under $0.08\%$ of entries on stories and arithmetic versus $88.74\%$ on drawing templates. These are structural counts. Section~\ref{blocks} tests a separate aligned-block kernel.

\paragraph{Model and inputs.}
Two causal width-three convolutions with otherwise positionwise operations precede the first attention layer of LFM2-8B-A1B~\cite{lfm2,transformers}. The last five tokens including the current one fix the state before rotation. Short initial contexts remain distinct. The receptive field argument ends at the first attention layer. ContextOnce~\cite{contextonce} uses such local contexts to reuse activations.

We took the first 48 eligible inputs per source from the offsets in references~\cite{stories,gsm,drawing}. Each has 192 tokens including the beginning token. We excluded 1,027 distinct 96-token starts from earlier slots and rejected duplicates of newly accepted starts. The drawing filter admitted Turtle or PIL completions. All selected programs used Turtle and shared 55 initial tokens. Arithmetic includes the worked answers.

\begin{table}[!ht]
\centering\small
\begin{tabular}{lrrrrr}
\toprule
Source & Separate & Prefix trie & Absolute & Pooled & Saved vs.\ trie\\
\midrule
Stories &879,988&879,032&879,027&878,858&0.0198\%\\
Arithmetic &879,665&880,114&880,113&879,492&0.0707\%\\
Turtle &878,592&784,503&88,581&88,361&88.7367\%\\
\bottomrule
\end{tabular}
\caption{Positive-lag entries per head, from 880,128 unshared entries per source.}\label{tab:structure}
\end{table}

The first value component differed between positions zero and one in every input. Table~\ref{tab:structure} sums per-input triple counts under Separate and counts their union under Pooled. The trie charges $k-1$ entries per distinct length-$k$ prefix. Separate and trie can differ in either direction. Absolute retains both types and both absolute positions. On Turtle it accounts for 695,922 of the 696,142 entries saved beyond the trie. Ignoring the common shift saves just 220 more. At 48 tokens prefix reuse explains the entire Turtle saving.

\paragraph{First-head precision.}
Repeated contexts gave identical pre-rotation queries, keys and values in CPU FP32. We reused each triple's first rotated score and recomputed softmax and value products. Table~\ref{tab:precision} compares with eager output before projection on 889,344 scores including self and 9,216 rows per source. A row changes when any of its 64 entries differs. Relative error divides the Frobenius error by the original output norm.

\begin{table}[!ht]
\centering\small
\begin{tabular}{lrrrr}
\toprule
Source & Changed scores & Changed rows & Peak $|\Delta y|$ & Relative error\\
\midrule
Stories &270&137&$2.25\times 10^{-8}$&$5.49\times 10^{-8}$\\
Arithmetic &855&364&$8.20\times 10^{-8}$&$7.37\times 10^{-8}$\\
Turtle &1,885&564&$2.42\times 10^{-8}$&$6.35\times 10^{-8}$\\
\bottomrule
\end{tabular}
\caption{First-head discrepancies after reusing rotated scores.}\label{tab:precision}
\end{table}

Absolute positions removed all observed score mismatches, consistent with known rounding effects~\cite{wang}. Independent checkpoint reconstruction reproduced the counts and errors.

\section{An exploratory CPU comparison}\label{blocks}
The kernel shares 16-key blocks by absolute query position and type, absolute block position and visible key types. Each type here determines its value. For scaled scores $a_j$ and visible block $B$, compute $m_B=\max_{j\in B}a_j$ and
\[
 (z_B,u_B)=\sum_{j\in B}e^{a_j-m_B}(1,v_j).
\]
Multiply each pair by $\exp(m_B-\max_C m_C)$, sum and divide the vector by the scalar. This standard merge~\cite{flashinfer,hydragen} uses extra exponentials. The prefix control shares only rows with identical token prefixes using the same custom kernel.

\paragraph{Timing boundary.}
One plan serves 32 width-64 query heads with separate scores and eight KV heads. Each local and prefix trial pays for planning, index validation, packing, allocation, execution and reordering. Aligned projection checks are untimed. PyTorch SDPA~\cite{pytorch} includes KV expansion. Prepacked SDPA receives expanded contiguous inputs free and may retain its output layout. We exclude tokenization, other layers, projections and rotation throughout.

\begin{table}[!ht]
\centering\small
\begin{tabular}{llrrrr}
\toprule
Panel (size)&Source&SDPA&Prepacked&Prefix&Local\\
\midrule
Initial (48)&Stories&313.5&253.5&473.3&469.8\\
&Arithmetic&333.5&259.9&499.4&520.6\\
&Turtle&275.9&246.4&403.0&160.3\\
\midrule
Later (48)&Stories&330.4&261.7&452.1&449.8\\
&Arithmetic&307.1&263.7&481.9&450.7\\
\midrule
Exploratory (24)&Stories&152.1&119.0&208.5&208.7\\
&Arithmetic&140.9&118.9&209.6&221.5\\
&Turtle&146.8&130.4&204.3&99.2\\
\bottomrule
\end{tabular}
\caption{Median milliseconds for 32 heads at 192 tokens on one CPU thread.}\label{tab:heads}
\end{table}

Table~\ref{tab:heads} uses nine interleaved FP32 trials after two warmups per method. Order was shuffled with a fixed seed and unbalanced. Affinity and host load were uncontrolled. Prefix and local matched unshared C++ bitwise. Relative error against SDPA was below $8\times 10^{-7}$.

\paragraph{Selection and limits.}
We chose all-head timing after inspecting the single head. On Turtle its local setup alone took 31.16 ms against 6.70 ms for SDPA. After the initial 32-head comparison, we fixed the protocol for later inputs and excluded 2,715 previous eligible 96-token starts. Only 24 new drawing records qualified, so none of three planned 48-program replications was available. The two full controls again favored prepacked SDPA.

The smaller exploratory run used these 24 Turtle programs, again with 55 shared initial tokens, and the first 24 records of each later control. Local took less time than prepacked SDPA in seven of nine rounds on this Turtle panel and in none on the smaller controls. Extraction batches changed from 16 to 8. On Turtle the interquartile ranges were 96.4--153.1 ms for local and 118.9--135.2 ms for prepacked SDPA. Repeated trials on fixed inputs measure timing variation. Generalization to other workloads, optimized prefix serving and complete model inference remains untested.

\end{document}